\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{enumitem,booktabs}
\usepackage[T1]{fontenc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Deciding identities in infinite-dimensional Hilbert lattices},
  pdfauthor={Zhenyu Sun},pdfsubject={Quantum logic and the equational theory of closed subspaces}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\FF}{\mathcal F}
\newcommand{\TT}{\mathcal T}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\nn}{\mathbb N}
\newcommand{\er}{\exists\mathbb R}
\newcommand{\coer}{\mathrm{co}\text{-}\exists\mathbb R}
\newcommand{\Bil}{\operatorname{Bil}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}_{+}}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\ArX}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}}
\newcommand{\DOI}[1]{\mbox{\href{https://doi.org/#1}{\textsc{doi}\,\nolinkurl{#1}}}}

\title{Deciding identities in infinite-dimensional Hilbert lattices}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We prove that the equational theory of the ortholattice of closed subspaces is decidable for every infinite-dimensional real or complex Hilbert space. In a join, a sum can converge while both summands grow unboundedly. We assign a space of bilinear forms to each pair of nodes in a term tree. Positive semidefinite matrices identify exactly which combinations must converge with the output under every assignment held fixed along the sequence.

A separation argument lets us approximate these combinations while preserving all earlier inner products. Iteration realizes the data in one separable Hilbert space. For terms given by syntax trees, validity and failure each reduce in polynomial time to feasibility of quadratic equations over the reals.
\end{abstract}

\begingroup
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup

\section{Introduction}\label{sec:intro}

For a Hilbert space~$\HH$, write~$\LL(\HH)$ for the ortholattice of closed linear subspaces with constants~$0,\mathbf 1$ and operations
\begin{equation*}
 U\wedge V=U\cap V\,,\qquad U\vee V=\overline{U+V}\,,\qquad U\mapsto U^\perp\,.
\end{equation*}
An identity~$s=t$ is valid if the two finite terms have the same value for every assignment of closed subspaces to their variables. Dunn, Hagge, Moss and Wang asked whether validity is decidable in infinite dimension~\cite[\S4, question~(1)]{DHMW}. The question recurs in Herrmann and Ziegler~\cite[\S7]{HZ} and as Problem~6 of Harding and Wang~\cite[p.~9]{HW}.

\begin{theorem}\label{thm:main}
All infinite-dimensional real and complex Hilbert spaces have the same equational theory in this signature, and this theory is decidable. For terms encoded as syntax trees, the language of valid equations belongs to~$\er\cap\coer$ and hence to~$\mathrm{PSPACE}$.
\end{theorem}

Here~$\er$ denotes the class of decision problems polynomial-time many-one reducible to the existential theory of the reals, and~$\coer$ is its complement class. The input size counts occurrences, including each occurrence of a repeated subterm.

The absence of premises is essential. Fritz~\cite[Theorem~14 and Remark~16]{Fritz} proves undecidability for implications whose premises impose simultaneous constraints on the assigned subspaces, even for a fixed separable infinite-dimensional complex Hilbert space. For identities without premises in all orthomodular lattices, Higuchi~\cite[Theorem~1.1 and p.~2]{Hig} reports undecidability and explicitly leaves the Hilbert-space problem aside. Our inputs have no premises and our variables range over closed subspaces.

\subsection{The obstruction at a join}

The modular identity~\cite[(6)]{DHMW}
\begin{equation}\label{eq:mod}
 (X\wedge C)\vee(Y\wedge C)=((X\wedge C)\vee Y)\wedge C
\end{equation}
holds in every finite dimension. Indeed, if~$x\in X\cap C$ and~$y\in Y$, then~$x+y\in C$ forces~$y\in C$, and all sums of subspaces are closed in finite dimension. The same argument fails for a limit of sums.

To see exactly what can happen, put~$K=\ell^2(\nn;\RR)$, let~$De_n=e_n/n$ for~$n\ge1$, and take~$h=(1/n)_{n\ge1}$. In~$K\oplus K$ set
\begin{equation*}
 X=K\oplus0\,,\qquad Y=\{(v,Dv):v\in K\}\,,\qquad C=K\oplus\RR h\,.
\end{equation*}
As~$D$ is bounded, its graph~$Y$ is closed. The range of~$D$ contains every finitely supported vector but misses~$h$ since~$(1,1,\ldots)\notin K$. Hence~$X\vee Y=\mathbf 1$ and, by injectivity of~$D$,~\mbox{$Y\cap C=0$}. The two sides of~\eqref{eq:mod} are~$X$ and~$C$. The vector~$(0,h)$ belongs to~$C$ but lies outside~$X$. To approximate it in~$X\vee Y$, set~\mbox{$v_m=\sum_{n=1}^m e_n$}. Then
\begin{equation*}
 (-v_m,0)+(v_m,Dv_m)\longrightarrow(0,h)\,,\qquad \|v_m\|=\sqrt m\,.
\end{equation*}
Since~$h\notin\ran D$, the vector~$(0,h)$ admits no decomposition in~$X+Y$. Requiring convergent summands would therefore lose this witness.

\subsection{Reduction to one vector and proof strategy}

For closed subspaces~$S,T$, the intersection~$S\cap T$ is a closed subspace of~$S\vee T$. Its orthogonal complement within~$S\vee T$ vanishes exactly when~$S=T$. Consequently~$s=t$ fails precisely when
\begin{equation}\label{eq:diff}
 u=(s\vee t)\wedge(s\wedge t)^\perp
\end{equation}
can contain a nonzero vector. This is \emph{weak satisfiability} in the terminology of~\cite[\S2]{HZ}. Strong satisfiability would require an assignment making~$u=\mathbf 1$. Push complements to the leaves using De Morgan's laws and double orthocomplementation, and simplify constants by the lattice laws. If the resulting term is constant, the equation is valid exactly for~$u=0$. Otherwise the tree has literal leaves~$X,X^\perp$ and operations~$\wedge,\vee$.

We work over~$\RR$. Realification preserves intersections and closed sums. It preserves orthogonal complements because testing real orthogonality to both~$v$ and~$iv$ tests complex orthogonality to~$v$. Conversely, complexification sends a closed real subspace~$U$ to~$U+iU$ and preserves all three operations by taking real and imaginary parts. A counterexample on a separable infinite-dimensional space extends to any larger space over the same field by taking an arbitrary assignment on the orthogonal complement. Term evaluation respects orthogonal direct sums, as is seen first for meets and complements and then for joins by De Morgan's law.

The proof keeps track of the vectors needed to witness membership at each node. At a meet the same vector serves both children. At a join we must distinguish the sum from the two summands. For an orthogonal sum, convergence of the sum forces convergence of both parts. In the graph example neither part converges. The general case lies between these extremes.

Sections~\ref{sec:matrix} and~\ref{sec:tree} use positive semidefinite matrices to select the linear combinations that are controlled by the output of a subterm. Section~\ref{sec:nec} shows that the selected combinations extend continuously to the closure of the outputs. Conversely, in Section~\ref{sec:real} the very matrix that certifies control bounds the error when we add approximating vectors to an existing configuration. This lets us satisfy countably many approximation requirements without changing any earlier vector. Corollary~\ref{cor:effective} gives an effective description of counterexamples. Proposition~\ref{prop:complex} proves the complexity bound. Section~\ref{sec:checks} gives examples.

\section{Control of coordinates by the output norm}\label{sec:matrix}

Let~$E$ be a finite-dimensional real Euclidean space. A linear map~$T\colon E\to\HH$ specifies a tuple of vectors in a real Hilbert space. We call~$T$ a \emph{block} and single out one vector~$b\in E$ so that the output of the block is~$Tb$. At a join, for instance, we can take~$b=p+q$ and use~$Tp$ and~$Tq$ for the two summands. Suppose we know a linear space~$S$ of symmetric matrices containing the Gram matrices~$T^*T$ of a linear family of blocks. We seek the directions~$v$ for which convergence of the outputs forces convergence of~$Tv$.

Write~$\Sym(E)$ for the symmetric matrices on~$E$, with inner product~$\inner{Q}{G}=\tr(QG)$, and put~$G[v]=\inner{v}{Gv}$. For a linear subspace~$L\subseteq\Sym(E)$ define
\begin{equation*}
  \supp(L)=\sum_{\substack{G\in L\\G\succeq0}}\ran G\,.
\end{equation*}
A finite number of ranges span this sum. The kernel of a sum of positive semidefinite matrices is the intersection of their kernels, so a single positive semidefinite element of~$L$ has range~$\supp(L)$. In particular, the support is all of~$E$ precisely when~$L$ contains a positive definite matrix. On the zero space we regard the zero form as positive definite.

Assume now that~$G_0\in S$ is positive definite. We use the kernel~$D$ of the output functional on~$S$ to select the controlled subspace~$B$. Put
\begin{equation}\label{eq:bd}
  D=\{G\in S:G[b]=0\}\,,\qquad B=\supp(D^\perp)\,.
\end{equation}
Here~$D^\perp$ is taken in~$\Sym(E)$. Since~$bb^\top\in D^\perp$, we have~$b\in B$. If~$b=0$, then~$B=0$, because a positive semidefinite matrix orthogonal to~$G_0$ must vanish.

\begin{lemma}[Control and extension]\label{lem:key}
For the data in~\eqref{eq:bd}, the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a constant~$c$ such that for every~$G\in S$ with~$G\succeq0$,
\begin{equation*}
 G[v]\le c\|v\|^2G[b]\qquad(v\in B)\,.
\end{equation*}
\item Suppose~$M\in\Sym(E)$ vanishes on~$B\times B$. For each~$\delta>0$ there is a~$D_0\in D$ such that
\begin{equation}\label{eq:slack}
 P=M+\delta G_0+D_0\succ0\,.
\end{equation}
Every such~$P$ satisfies~$P[b]=\delta G_0[b]$ and~$P[v]\le c\delta G_0[b]\|v\|^2$ for~$v\in B$, with the same~$c$ as in~\textup{(i)}.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose~$Q\succeq0$ in~$D^\perp$ with range~$B$. For~$b\ne0$, the functional~$G\mapsto\tr(QG)$ on~$S$ vanishes on the kernel of~$G\mapsto G[b]$. Hence
\begin{equation}\label{eq:trace}
 \tr(QG)=\frac{\tr(QG_0)}{G_0[b]}\,G[b]\qquad(G\in S)\,.
\end{equation}
If~$\lambda$ is the least eigenvalue of~$Q$ on~$B$, then~$\lambda>0$ and~$vv^\top\preceq\lambda^{-1}\|v\|^2 Q$ for~$v\in B$. Pairing with~$G\succeq0$ proves~(i) with~$c=\tr(QG_0)/(\lambda G_0[b])$. For~$b=0$ take~$c=0$.

If the affine space in~\eqref{eq:slack} missed the open positive definite cone, separation would give a nonzero~$Z\in\Sym(E)$ with
\begin{equation*}
 \sup_{Y\in D}\tr\bigl(Z(M+\delta G_0+Y)\bigr)
 \le \inf_{A\succ0}\tr(ZA)\,.
\end{equation*}
Finiteness forces~$Z\perp D$ on the left and~$Z\succeq0$ on the right, where the infimum is then zero. Thus~$\ran Z\subseteq B$ and~$\tr(ZM)=0$. This gives~$\delta\tr(ZG_0)\le0$, contradicting~$G_0\succ0$.

Finally,~$M[b]=D_0[b]=0$. Although~$P$ need not lie in~$S$, we have~$\tr(QP)=\delta\tr(QG_0)$, since~$\ran Q=B$ and~$Q\perp D$. For~$B\ne0$ the comparison following~\eqref{eq:trace} gives the estimate. For~$B=0$ it is vacuous.
\end{proof}

Part~(i) applies to the Gram matrix of a difference of blocks in a linear family. Consequently, whenever the outputs are Cauchy, the restrictions of the blocks to~$B$ are Cauchy in operator norm. To see the force of~(ii), let~$\Pi$ be the orthogonal projection onto~$B^\perp$. Take~$M=-m^2\Pi$ and~$\delta=m^{-2}$ for~$m\ge1$. The resulting matrices~$G_m=m^{-2}G_0+D_0$ satisfy
\begin{equation}\label{eq:escape}
 G_m\in S\,,\qquad G_m\succ m^2\Pi\,,\qquad G_m[b]=m^{-2}G_0[b]\,.
\end{equation}
Thus the output norm can tend to zero while the norm in every direction outside~$B$ tends to infinity. So far this is a statement about matrices. Corollary~\ref{cor:sharp} will realize the whole sequence for a single assignment of closed subspaces.

\section{A finite test on the term tree}\label{sec:tree}

We now construct linear constraints on the Gram matrices at each occurrence of a subterm. The construction also keeps track of pairings between different occurrences. This allows us to impose orthogonality between the two signs of a variable even when the corresponding leaves lie far apart in the tree.

Number the nodes so that every child precedes its parent, and let~$r$ denote the root. Node~$i$ has a Euclidean space~$E_i$, an output vector~$b_i\in E_i$ and a subspace~$B_i\subseteq E_i$ containing~$b_i$. A block of type~$i$ is a linear map~$T\colon E_i\to\HH$. For every child~$j$ we specify a target~$a_{ij}\in E_i$. We will approximate~$Ta_{ij}$ by outputs of type~$j$. For the families in Section~\ref{sec:nec}, such approximations also have limits on~$B_j$. We reserve coordinates for those limits at the parent.

\subsection{Coordinates and targets}

Start with the following local coordinates. The letters~$p,q$ denote basis vectors local to one node.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Node & Local space~$A_i$ & Output~$b_i$ & Targets~$(a_{ij},a_{ik})$\\
\midrule
Literal & $\RR p$ & $p$ & ---\\
Meet & $\RR p$ & $p$ & $(p,p)$\\
Join & $\RR p\oplus\RR q$ & $p+q$ & $(p,q)$\\
\bottomrule
\end{tabular}
\end{center}
At a meet the same vector must lie in both children. At a join a single block produces an algebraic sum. A parent can use a limit of such sums.

Let~$j$ range over the children of~$i$. Their data have already been computed. With~$\iota_j$ denoting the inclusion of the indicated copy of~$B_j$, start with
\begin{equation}\label{eq:parent}
 E_i=\left(A_i\oplus\bigoplus_j B_j\right)
 \Big/\Span\{a_{ij}-\iota_j b_j:j\text{ a child of }i\}\,.
\end{equation}
Keep the names of the vectors in the quotient, and write~$f_{ij}\colon B_j\to E_i$ for the induced maps. Thus
\begin{equation}\label{eq:target}
 f_{ij}b_j=a_{ij}\,.
\end{equation}
The maps may have kernels. In particular,~$b_j=0$ forces~$a_{ij}=0$. We may identify a quotient with the orthogonal complement of the relation space, or use any surjection with that kernel onto a Euclidean space. We will only use the quotient property and the fact that the images of~$A_i$ and the~$B_j$ span~$E_i$.

\subsection{Pairings and their restrictions}

For two blocks~$T,V$ of types~$i,k$, write~$T^*V$ for the bilinear form~$(v,w)\mapsto\inner{Tv}{Vw}$. We compute linear spaces
\begin{equation*}
 \FF_{ik}\subseteq\Bil(E_i,E_k)\,,\qquad \FF_{ki}=\FF_{ik}^{\top}
\end{equation*}
of permitted pairings. To see what to require, suppose blocks~$T_n$ of type~$j$ satisfy~$T_n|_{B_j}\to Tf_{ij}$. Pairing with a fixed~$V$ gives a limit on~$B_j\times E_k$. The forms~$T_n^*V$ may have no limit on~$E_j\times E_k$, but their restrictions belong to a finite-dimensional linear space, which is closed. The limiting restriction therefore has a lift to that space of full pairings.

For the current node~$i$, compute~$\FF_{ik}$ in order of increasing~$k<i$ and then compute~$\FF_{ii}$. In each case take all bilinear forms~$L$ satisfying the following requirements.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If~$i,k$ are opposite literals of the same variable, require~$L(b_i,b_k)=0$.
\item For each child~$j$ of~$i$, there is an~$L'\in\FF_{jk}$ such that
\begin{equation}\label{eq:first}
 L(f_{ij}v,w)=L'(v,w)\qquad(v\in B_j,\ w\in E_k)\,.
\end{equation}
\item For each child~$h$ of~$k$, there is an~$L''\in\FF_{ih}$ such that
\begin{equation}\label{eq:second}
 L(v,f_{kh}w)=L''(v,w)\qquad(v\in E_i,\ w\in B_h)\,.
\end{equation}
\end{enumerate}
Eliminate the separate lifts from this homogeneous system to get~$\FF_{ik}$. For~$k<i$, (b) uses only earlier nodes and~(c) uses~$(i,h)$ with~$h<k$. For~$k=i$, both use pairs just computed. Transposition interchanges~(b) and~(c), so the rules hold in either order. In particular~$\FF_{ii}$ is transpose invariant. Pairings of distinct blocks of type~$i$ need not be symmetric.

\subsection{Two support computations}

First remove coordinates that must vanish. Set
\begin{equation}\label{eq:support}
 S_i=\FF_{ii}\cap\Sym(E_i)\,,\qquad U_i=\supp(S_i)\,.
\end{equation}
If~$T^*T\in S_i$, then~$T$ vanishes on~$U_i^\perp$. When~$U_i\ne E_i$, project~$E_i$ onto~$U_i$ and apply the same projection to~$b_i$, the targets and the maps~$f_{ij}$. Recompute \emph{all} pairing spaces involving~$i$ by the rules above, including~$\FF_{ii}$, and repeat~\eqref{eq:support}. The dimension drops at each proper projection. No earlier node changes.

Once~$U_i=E_i$, choose~$G_i^0\succ0$ in~$S_i$. The second support computation selects the coordinates to pass to the parent. Set
\begin{equation}\label{eq:finalb}
 D_i=\{G\in S_i:G[b_i]=0\}\,,\qquad B_i=\supp(D_i^\perp)
 \quad\text{in }\Sym(E_i)\,.
\end{equation}
This completes node~$i$. The proposed test for weak satisfiability is
\begin{equation}\label{eq:test}
 b_r\ne0\,.
\end{equation}

\paragraph{Three kinds of join.}
Use orthonormal coordinates for the surviving literal vectors. For distinct~$X,Y$ the join~$X\vee Y$ has unrestricted pairings. Thus~$S=\Sym(\RR^2)$ and~$D^\perp=\RR bb^\top$ for~$b=p+q$. Only~$\RR b$ passes to the parent. For~$X\vee X^\perp$ the off-diagonal entries vanish by~\eqref{eq:first} and~\eqref{eq:second}. Now~$D$ consists of trace-zero diagonal forms, so~$I\in D^\perp$ and both coordinates pass to the parent. At~$X\wedge X^\perp$ the targets coincide. Orthogonality forces the only diagonal entry to vanish, and the first support computation removes the entire space.

For~$X\vee(X^\perp\vee X)$ write~$p,q,w$ for the literal coordinates in order. The inner join passes both coordinates. The only restrictions at the outer join are~$G_{pq}=G_{qw}=0$ for symmetric~$G$. With~$b=p+q+w$ we get
\begin{equation*}
 G[b]=G[p+w]+G[q]\,.
\end{equation*}
For~$G\succeq0$ this bounds both terms by~$G[b]$, so~\eqref{eq:escape} puts~$p+w$ and~$q$ in~$B$. Conversely, the permitted form~$(p-w)(p-w)^\top$ kills~$b$. Lemma~\ref{lem:key}(i) forces~$B\subseteq(p-w)^\perp$. Hence~\mbox{$B=\Span\{p+w,q\}$}. The output determines the sum of the two vectors in~$X$, which may cancel each other.

\section{From subspaces to blocks}\label{sec:nec}

Fix an assignment in a real Hilbert space~$\HH$, and let~$W_i$ be the closed subspace obtained by evaluating the subterm at~$i$. We associate to this assignment a linear family~$\TT_i$ of blocks at every node. At a join we will obtain a dense set of outputs in~$W_i$. To use an arbitrary vector of~$W_i$ at the next meet, we need to recover the controlled coordinates even at a limit of outputs.

\begin{proposition}\label{prop:nec}
For each assignment there are linear spaces~$\TT_i\subseteq\operatorname{Hom}(E_i,\HH)$ satisfying
\begin{align}
 \overline{\{Tb_i:T\in\TT_i\}}&=W_i\,,\label{eq:dense}\\
 T^*V&\in\FF_{ik}\qquad(T\in\TT_i,\ V\in\TT_k)\,.\label{eq:cross}
\end{align}
In particular,~$W_r\ne0$ implies~$b_r\ne0$.
\end{proposition}

\begin{proof}
We construct the families in the order of the nodes. Suppose first that~$j$ has been completed. For~$T,V\in\TT_j$ the block~$T-V$ belongs to~$\TT_j$. Its Gram matrix lies in~$S_j$ by~\eqref{eq:cross}. Lemma~\ref{lem:key}(i) gives
\begin{equation*}
 \|(T-V)|_{B_j}\|_{\mathrm{op}}^2\le c_j\|(T-V)b_j\|^2\,.
\end{equation*}
Thus equal outputs give equal restrictions, and the map from an output to its restriction is linear and bounded. By~\eqref{eq:dense} it extends uniquely to a bounded linear map
\begin{equation}\label{eq:cont}
 \Lambda_j\colon W_j\longrightarrow\operatorname{Hom}(B_j,\HH)\,,
 \qquad \Lambda_j(Tb_j)=T|_{B_j}\quad(T\in\TT_j)\,.
\end{equation}
Continuity gives~$\Lambda_j(x)b_j=x$ for all~$x\in W_j$. If~$b_j=0$, both~$W_j$ and~$B_j$ are zero.

\emph{Choosing the new family.}
At node~$i$ start with all maps on~$A_i$ given by the following choices. At a literal let~$Tp$ run through~$W_i$. At a meet let~$Tp$ run through~$W_j\cap W_k$. At a join choose~$Tp\in W_j$ and~$Tq\in W_k$ independently. The outputs fill~$W_i$ in the first two cases and~$W_j+W_k$ in the last. For each child~$j$ extend the map to its additional coordinates by
\begin{equation}\label{eq:virtual}
 Tf_{ij}v=\Lambda_j(Ta_{ij})v\qquad(v\in B_j)\,.
\end{equation}
At~$v=b_j$ this is precisely the relation in~\eqref{eq:parent}, so the maps descend to the quotient. They form a linear family with the same outputs as before.

\emph{Checking the pairings.}
We verify the defining conditions of~$\FF_{ik}$ in the order used to compute them. Opposite literals are orthogonal. For~\eqref{eq:first} take a current block~$T$ at~$i$, a block~$V$ at~$k$, and a child~$j$ of~$i$. Choose~$T_n\in\TT_j$ with~$T_n b_j\to Ta_{ij}$. By~\eqref{eq:cont} and~\eqref{eq:virtual},
\begin{equation*}
 T_n|_{B_j}\longrightarrow Tf_{ij}\qquad\text{in operator norm.}
\end{equation*}
The forms~$T_n^*V$ lie in~$\FF_{jk}$ by the pairings already verified. Their restrictions to~$B_j\times E_k$ converge to~$(v,w)\mapsto\inner{Tf_{ij}v}{Vw}$. The image of~$\FF_{jk}$ under restriction is a finite-dimensional linear subspace, hence closed. This supplies the lift in~\eqref{eq:first}.

For~\eqref{eq:second}, take blocks~$V_n\in\TT_h$ with~$V_n b_h\to Va_{kh}$ and restrict~$T^*V_n\in\FF_{ih}$ to~$E_i\times B_h$. The limit gives the required second lift by the same closedness argument. When~$k=i$, the two arguments use~$\FF_{ji}$ and~$\FF_{ih}$, which we have just checked for the current family. They apply to two arbitrary members of that family. Only linear images of linear spaces are used here, so no closedness property of projected positive semidefinite cones is needed.

\emph{Passing to each smaller space.}
Since~$T^*T\in S_i$ is positive semidefinite,~$\ran(T^*T)\subseteq U_i$. Every current map therefore vanishes on~$U_i^\perp$ and factors through the projection onto~$U_i$. Its output, its targets in~$\HH$ and the identities~\eqref{eq:virtual} are unchanged. The pairing argument applies afresh to the factored maps each time the algorithm recomputes the spaces. Take the last family as~$\TT_i$. This proves both induction assertions.
\end{proof}

We will use the families just constructed, with all the indicated choices allowed. At a literal, membership means~$Tb_i\in W_i$. At an internal node a block~$T$ belongs to~$\TT_i$ precisely when~$Ta_{ij}\in W_j$ and~\eqref{eq:virtual} holds for every child~$j$. Indeed, let~$\pi_i\colon A_i\oplus\bigoplus_j B_j\to E_i$ be the composite quotient map. The conditions say that~$T\pi_i$ is one of the allowed choices on every summand of~\eqref{eq:parent}. Its factor through~$\pi_i$ is unique by surjectivity, hence equals~$T$.

\section{Simultaneous realization in a Hilbert space}\label{sec:real}

Set~$\HH=\ell^2(\nn;\RR)$. Our aim is to realize finitely many prescribed blocks as members of the families in Proposition~\ref{prop:nec} for a single assignment. We first construct approximations for every child of every block. Only then will we choose the subspaces for the variables.

Call a finite list of blocks~$T_\alpha\colon E_{i_\alpha}\to\HH$ \emph{admissible} if
\begin{enumerate}[label=\textup{(\roman*)}]
\item the map~$\bigoplus_\alpha E_{i_\alpha}\to\HH$ given by~$(v_\alpha)\mapsto\sum_\alpha T_\alpha v_\alpha$ is injective, and
\item $T_\alpha^*T_\beta\in\FF_{i_\alpha i_\beta}$ for every pair of indices, including equal indices.
\end{enumerate}
Blocks may repeat a type. Their images form an algebraic direct sum, so we may prescribe a functional separately on each image even when the images are not orthogonal.

\subsection{Extension by one block}

\begin{lemma}\label{lem:step}
Let~$T$ have type~$i$ on an admissible list, and let~$j$ be a child of~$i$. For each~$\epsilon>0$ we can append a block~$V$ of type~$j$, preserving admissibility and all old blocks, with
\begin{equation*}
 \|Vb_j-Ta_{ij}\|<\epsilon\,,\qquad
 \|V|_{B_j}-Tf_{ij}\|_{\mathrm{op}}<\epsilon\,.
\end{equation*}
\end{lemma}

\begin{proof}
Write~$E=E_j$, $b=b_j$, $B=B_j$ and~$f=f_{ij}$. Let~$K$ be the span of all old images. For~$E=0$ the zero map suffices by~\eqref{eq:target}. Otherwise we determine the components of~$V$ in~$K$ and~$K^\perp$ in that order.

\emph{The projection onto~$K$.}
For each old block~$T_\alpha$ apply~\eqref{eq:first} to~$T^*T_\alpha$. This gives a form~$L_\alpha\in\FF_{j i_\alpha}$ with
\begin{equation*}
 L_\alpha(v,w)=\inner{Tfv}{T_\alpha w}\qquad(v\in B,\ w\in E_{i_\alpha})\,.
\end{equation*}
Put~$F=\bigoplus_\alpha E_{i_\alpha}$ and let~$A\colon F\to K$ have columns given by the old blocks. Write~$L=(L_\alpha)_\alpha$ for the horizontal concatenation of the chosen forms. Since~$A$ is injective,~$\Gamma=A^*A$ is positive definite. Set
\begin{equation*}
 R=A\Gamma^{-1}L^\top\colon E\longrightarrow K\,.
\end{equation*}
Then~$R^*A=L$, so all the separately chosen pairings hold simultaneously. For~$v\in B$, the vectors~$Rv$ and~$Tfv$ lie in~$K$ and have identical pairings with its spanning vectors. Thus
\begin{equation}\label{eq:R}
 R^*T_\alpha=L_\alpha\quad\text{for every }\alpha\,,\qquad
 R|_B=Tf\,,\qquad R^*R=L\Gamma^{-1}L^\top\,.
\end{equation}
If~$F=0$, take~$R=0$ and interpret the last product as zero.

\emph{A form on the new coordinates.}
The old list includes~$T$ itself, so~$R^*T\in\FF_{ji}$. Apply the second lift~\eqref{eq:second} to this pairing along the same edge~$i\to j$. It gives~$C\in\FF_{jj}$ with
\begin{equation*}
 C(u,v)=\inner{Ru}{Tfv}=\inner{Ru}{Rv}\qquad(u\in E,\ v\in B)\,.
\end{equation*}
By transpose invariance,~$H_0=(C+C^\top)/2$ lies in~$S_j$. Symmetrization retains the equality with~$R^*R$ on~$B\times B$. The mixed entries can change, and~$H_0$ may be indefinite.

In particular, this construction accommodates a map~$f$ with a kernel. For~$b\ne0$ take~$Q\in D_j^\perp$ positive semidefinite with range~$B$, and let~$\lambda>0$ be its least eigenvalue on~$B$. By~\eqref{eq:trace} applied to~$H_0$,
\begin{equation*}
 \lambda\|Tf\|_{\mathrm{HS}}^2
 \le \tr(QR^*R)=\tr(QH_0)
 =\frac{\tr(QG_j^0)}{G_j^0[b]}\,\|Ta_{ij}\|^2\,.
\end{equation*}
Here the squared Hilbert--Schmidt norm sums~$\|Tfv\|^2$ over an orthonormal basis of~$B$. Thus a zero target forces~$Tf=0$ on all of~$B$. For~$b=0$ we already have~$B=0$.

\emph{The component in~$K^\perp$.}
Apply Lemma~\ref{lem:key}(ii) to~$M=H_0-R^*R$, which vanishes on~$B\times B$. Choose~$\delta>0$ with~$(1+c_j)\delta G_j^0[b]<\epsilon^2$. For some~$D_0\in D_j$ we obtain
\begin{equation*}
 H=H_0+\delta G_j^0+D_0\in S_j\,,\qquad
 P=H-L\Gamma^{-1}L^\top\succ0\,.
\end{equation*}
Thus~$P$ is the positive definite Schur complement of~$\Gamma$ in the desired joint Gram matrix
\begin{equation*}
 \begin{pmatrix}\Gamma&L^\top\\L&H\end{pmatrix}.
\end{equation*}
To realize this matrix with the old blocks fixed, use the infinite dimension of~$K^\perp$ to choose~$N\colon E\to K^\perp$ with~$N^*N=P$. Then~$V=R+N$ has~$V^*A=L$ and~$V^*V=H$. The joint Gram matrix is positive definite, so the enlarged list remains independent and hence admissible. Finally,~\eqref{eq:R} and~\eqref{eq:target} give
\begin{equation}\label{eq:error}
 \|Vb-Ta_{ij}\|^2=P[b]=\delta G_j^0[b]\,,\qquad
 \|V|_B-Tf\|_{\mathrm{op}}^2\le c_j\delta G_j^0[b]\,.
\end{equation}
Both bounds hold also for~$b=0$, when~$B=0$.
\end{proof}

\subsection{A common assignment and sufficiency}

The passage from a countable family of blocks to a counterexample uses only the first approximation in Lemma~\ref{lem:step}.

\begin{lemma}[Realization of outputs]\label{lem:outputs}
Consider a family of blocks in one real Hilbert space. Suppose that outputs at opposite literals of each variable are pairwise orthogonal across the two signs. Suppose also that for every block~$T$ of type~$i$ and each child~$j$ there are blocks~$V_m$ of type~$j$ in the family with~$V_m b_j\to Ta_{ij}$. Then a single assignment makes~$Tb_i\in W_i$ for every block in the family.
\end{lemma}

\begin{proof}
For each variable~$X$ take
\begin{equation}\label{eq:assignment}
 W_X=\overline{\Span}\{Tb_i:T\text{ is a block in the family at a positive occurrence }i\text{ of }X\}\,,
\end{equation}
with the empty span equal to zero. Each output at a negative occurrence is orthogonal to every generator and hence belongs to~$W_X^\perp$. This proves the assertion at all leaves.

Induct on the height of the subterm, treating all blocks of a given type together. For a block~$T$ at~$i$, the induction hypothesis puts~$V_m b_j$ in~$W_j$. Closedness gives~$Ta_{ij}\in W_j$ for each child. At a meet the two targets both equal~$Tb_i$, so this vector lies in the intersection. At a join their sum is~$Tb_i$, which thus lies in the algebraic sum. A target at the next level can be a limit of such sums.
\end{proof}

\begin{theorem}[Simultaneous realization]\label{prop:real}
Every finite admissible list in~$\ell^2(\nn;\RR)$ admits a single assignment for which every listed block~$T$ of type~$i$ satisfies~$Tb_i\in W_i$. For this same assignment each such~$T$ belongs to the family~$\TT_i$ of Section~\ref{sec:nec}.
\end{theorem}

\begin{proof}
At stage~$m=1,2,\ldots$, record the indices present at the beginning of the stage. For each recorded block~$T$ of type~$i$ and each child~$j$ of~$i$, adjoin one block of type~$j$ by Lemma~\ref{lem:step} with~$\epsilon=2^{-m}$. Apply the lemma to the entire list as it stands at that step, including blocks already added during this stage. Each stage is finite and leaves all previous vectors unchanged. Only finite Gram matrices are inverted, and the error bound~\eqref{eq:error} is independent of the norms of their inverses.

Each pair in the resulting countable family occurs together at a finite stage. In particular, outputs at opposite literals are orthogonal. Each block is recorded at every stage after its insertion. For each of its children the corresponding extensions therefore satisfy
\begin{equation}\label{eq:approximants}
 V_m b_j\longrightarrow Ta_{ij}\,,\qquad
 \|V_m|_{B_j}-Tf_{ij}\|_{\mathrm{op}}\longrightarrow0\,.
\end{equation}
The first limit and Lemma~\ref{lem:outputs} give the assertion about outputs for the entire family.

For the stronger assertion, induct again on height. At a literal, output membership suffices. At an internal node the approximants~$V_m$ belong to~$\TT_j$ by induction and~$Ta_{ij}\in W_j$ by the preceding proof. Now~\eqref{eq:cont} and the second limit give
\begin{equation*}
 \Lambda_j(Ta_{ij})=\lim_m\Lambda_j(V_m b_j)=\lim_m V_m|_{B_j}=Tf_{ij}\,.
\end{equation*}
These are exactly the conditions for~$T\in\TT_i$ at the end of Section~\ref{sec:nec}.
\end{proof}

We may also insert a further finite admissible list at the start of each stage, before recording indices, provided its images are orthogonal to all earlier images. The cross pairings are zero, and every inserted block is treated at all subsequent stages.

\paragraph{The root criterion.}
If~$b_r\ne0$, choose a single root block~$T_0$ with~$T_0^*T_0=G_r^0$. This list is admissible. The output assertion alone gives~$T_0b_r\in W_r$, and~$\|T_0b_r\|^2=G_r^0[b_r]>0$. Together with Proposition~\ref{prop:nec} this proves~\eqref{eq:test}. By Section~\ref{sec:intro}, whenever the simplified difference has a nonconstant tree,
\begin{equation}\label{eq:equiv}
 \LL(\HH)\models s=t\quad\Longleftrightarrow\quad b_r=0
\end{equation}
for every infinite-dimensional real or complex Hilbert space~$\HH$.

\subsection{Exactness of the finite data}

For a particular assignment additional coordinates may converge. For instance, when~$X$ and~$Y$ are assigned orthogonal subspaces, both summands in~$X\vee Y$ are continuous functions of their sum. For distinct variables the test passes only the sum to the parent. The following result explains this distinction.

\begin{corollary}\label{cor:sharp}
As the assignment in~$\ell^2(\nn;\RR)$ varies, the pairings~$T^*V$ with~$T\in\TT_i$, $V\in\TT_k$ fill~$\FF_{ik}$, even for~$i=k$. The closure of the set of Gram matrices~$T^*T$ for~$T\in\TT_i$ over all assignments is~$\{G\in S_i:G\succeq0\}$.

A direction~$v\in E_i$ belongs to~$B_i$ if and only if for every assignment and every sequence~$T_m\in\TT_i$ for that assignment, convergence of~$T_m b_i$ implies convergence of~$T_m v$. In fact, for each~$i$ there is a single assignment and a sequence~$T_m\in\TT_i$ such that
\begin{equation*}
 T_m b_i\longrightarrow0\,,\qquad
 \|T_m v\|\longrightarrow\infty\quad\text{for every }v\notin B_i\,.
\end{equation*}
\end{corollary}

\begin{proof}
The inclusions in the stated spaces follow from~\eqref{eq:cross}. For any~$L\in\FF_{ik}$, the matrix
\begin{equation*}
 \begin{pmatrix}tG_i^0&L\\ L^\top&tG_k^0\end{pmatrix}
\end{equation*}
is positive definite for sufficiently large~$t$, since after division by~$t$ it tends to a positive definite block diagonal matrix. Factor it as the joint Gram matrix of two blocks. They form an admissible list, so Theorem~\ref{prop:real} realizes~$L$. Each positive definite~$G\in S_i$ is realized by a one-block list. For singular~$G\succeq0$ in~$S_i$, use~$G+\eta G_i^0$ and let~$\eta\downarrow0$.

For~$v\in B_i$ the convergence assertion follows from~\eqref{eq:cont}. To prove the converse for all remaining directions at once, take~$G_m$ from~\eqref{eq:escape} at node~$i$. Start with the empty list and insert one block~$T_m$ with Gram matrix~$G_m$ orthogonally to the existing span at the start of stage~$m$. The proof of Theorem~\ref{prop:real} gives one assignment for all these blocks. Now~$\|T_m b_i\|^2=m^{-2}G_i^0[b_i]$, while~$\|T_m v\|^2>m^2\|\Pi_{B_i^\perp}v\|^2$ for~$v\notin B_i$, as required.
\end{proof}

\paragraph{A map with a kernel.}
Consider~$(X\vee X^\perp)\wedge X$. The join passes both coordinates~$p,q$ to the meet. Write~$p',q'$ for their images before the first support projection. The other child of the meet has target~$p'+q'$. For every permitted symmetric form~$G$ at the meet, lifting to the opposite literals gives
\begin{equation*}
 G(p',q')=G(p'+q',q')=0\,.
\end{equation*}
Hence~$G[q']=0$, so the first support projection kills~$q'$. The output survives by Proposition~\ref{prop:nec} with~$X=\HH$. Thus the map from the join has kernel~$\RR q$. If the initial list consists of a single meet block with output~$x\ne0$, choose orthonormal~$u,v\perp x$. Define a join block by
\begin{equation*}
 V_\eta p=x+\eta u\,,\qquad V_\eta q=\eta v\qquad(\eta>0)\,.
\end{equation*}
Its columns are orthogonal and independent together with~$x$. Its pairing with the meet block is the same as for the columns~$x,0$, which arise from the assignment~$X=\RR x$. Thus the enlarged list is admissible. The second column tends to zero while the first tends to~$x$. This is how the extension can remain injective at every step even when its prescribed limit has a kernel.

\section{Effectivity and complexity}\label{sec:effective}

We first compute~$\supp(L)$ by real algebraic sampling. For the complexity bound we will certify maximality of a proposed support by a short sequence of matrices.

\subsection{Exact computation and counterexamples}

Simplify~\eqref{eq:diff} and decide constant results immediately. Otherwise visit children before parents. At each node form~\eqref{eq:parent}, compute the pairings and repeat~\eqref{eq:support} until the support fills the current space. Store~$B_i$ from~\eqref{eq:finalb} before processing the next node. Return validity exactly when~$b_r=0$.

Each proper projection lowers the dimension. All initial coordinates are rational. For a linear space~$L$ given over the real algebraic numbers, we can compute its support as follows. Let~$d$ be the ambient dimension and find the largest~$k\in\{0,\ldots,d\}$ for which the following system has a solution.
\begin{equation*}
 G\in L\,,\qquad G=YY^\top\,,\qquad AGC=I_k\,.
\end{equation*}
Here~$G,Y$ are~$d\times d$ matrices, and~$A,C$ have sizes~$k\times d$ and~$d\times k$. The last equation forces~$\operatorname{rank}G\ge k$. Conversely, if the rank is at least~$k$, choose~$C$ so that~$GC$ has independent columns and take a left inverse~$A$. Decision and sampling over the reals give a real algebraic solution at maximal rank~\cite[Ch.~13]{BPR}. Its range is~$\supp(L)$, since adding a positive semidefinite element of~$L$ whose range is not contained in it would increase the rank. All subsequent linear operations preserve real algebraic data. This proves termination and decidability.

\begin{corollary}\label{cor:effective}
From a failing equation one can effectively enumerate, for each variable, finitely supported vectors with real algebraic entries whose closed complex spans give a counterexample in~$\ell^2(\nn;\CC)$.
\end{corollary}

\begin{proof}
For a constant nonzero difference use the zero assignment. Otherwise factor the positive definite root Gram matrix over the real algebraic numbers. At each extension solve the linear lifting equations and compute~$R=A\Gamma^{-1}L^\top$ in the span of the old vectors. Choose a positive rational~$\delta$ small enough for~\eqref{eq:error}, using the algebraic matrix~$Q$ in the proof of Lemma~\ref{lem:key} to compute the bound. Real algebraic sampling gives a correction~$D_0$ in~\eqref{eq:slack}. Factor~$P$ over the same field and realize~$N$ on finitely many coordinate axes outside all previous supports. The schedule in Theorem~\ref{prop:real} is effective. Enumerate the generators in~\eqref{eq:assignment} and take their closed complex spans, which complexifies the real assignment.
\end{proof}

Enumerating generators does not by itself compute the orthogonal projections onto their closed spans.

\subsection{Certificates for an exact support}

A positive semidefinite matrix with a given range certifies a lower bound on the support. For the reverse inclusion we use facial reduction~\cite{BW}. Write~$\Sym(U)$ for the symmetric matrices supported on~$U\subseteq E$, extended by zero on~$U^\perp$.

\begin{lemma}\label{lem:cert}
Let~$L\subseteq\Sym(E)$ be a linear subspace and~$d=\dim E$. A subspace~$W$ equals~$\supp(L)$ if and only if both of the following exist.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A matrix~$G\in L$ with~$G\succeq0$ and~$\ran G=W$.
\item Subspaces~$U_0=E,\ldots,U_d=W$ and matrices~$Q_a$ for~$0\le a<d$ with
\begin{equation*}
 0\preceq Q_a\in\Sym(U_a)\,,\qquad
 Q_a\perp L\cap\Sym(U_a)\,,\qquad
 U_{a+1}=U_a\cap\ker Q_a\,.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose~$Z\succeq0$ lies in~$L$ with range in~$U_a$. Then~$\tr(Q_a Z)=0$. This trace is the squared Frobenius norm of~$Q_a^{1/2}Z^{1/2}$, so~$Q_a Z=0$. Hence~$\ran Z\subseteq U_{a+1}$. Induction gives~$\supp(L)\subseteq W$, while~$G$ gives the opposite inclusion.

Conversely, let~$W=\supp(L)$ and take~$G$ with this range as in Section~\ref{sec:matrix}. If~$U_a$ strictly contains~$W$, then~$L\cap\Sym(U_a)$ misses the cone of forms positive definite on~$U_a$. Separating inside~$\Sym(U_a)$ gives a nonzero positive semidefinite~$Q_a$ orthogonal to this linear space, as in Lemma~\ref{lem:key}. Passing to~$U_a\cap\ker Q_a$ decreases the dimension and retains~$W$. At most~$d$ decreases are possible. After reaching~$W$ take all remaining~$Q_a=0$.
\end{proof}

The restriction to~$L\cap\Sym(U_a)$ is essential. In~$\Sym(\RR^3)$ consider
\begin{equation*}
 L=\{Z:Z_{11}=0,\ Z_{22}+2Z_{13}=0\}\,.
\end{equation*}
A positive semidefinite~$Z\in L$ has zero first row and then zero second row, so~$\supp(L)=\RR e_3$. With~$E_{ij}$ denoting matrix units,~$L^\perp$ is spanned by~$E_{11}$ and~$E_{22}+E_{13}+E_{31}$. Its positive semidefinite elements are multiples of~$E_{11}$ because the third diagonal entry vanishes. Only after using~$Q_0=E_{11}$ can we use~$Q_1=E_{22}$ on~$\Span\{e_2,e_3\}$ to certify the exact support.

\subsection{Polynomial-size real certificates}

\begin{proposition}\label{prop:complex}
For terms given by syntax trees, validity and failure each reduce in polynomial time to feasibility of a system of quadratic equations over the reals with integer coefficients.
\end{proposition}

\begin{proof}
We represent every intermediate linear space by its orthogonal projector in fixed ambient coordinates. It is important to certify the \emph{entire} solution space of every lifting problem. Certifying individual solutions would allow a smaller space of pairings, which might change the root test.

\emph{Linear operations.}
The orthogonal projector~$P$ onto~$\ran A$ is characterized by the existence of a matrix~$R$ with
\begin{equation}\label{eq:projector}
 P=P^\top\,,\qquad P^2=P\,,\qquad PA=A\,,\qquad AR=P\,.
\end{equation}
The last two equations force the two range inclusions. The projector onto~$\ker A$ is the identity minus the projector onto~$\ran A^\top$. An intersection is the kernel of the stacked complementary projectors. A linear image is the range of the given map composed with the domain projector. To form a quotient by a relation space~$J\subseteq U$, use~$P_U-P_J$, the projector onto~$U\cap J^\perp$. These operations include zero-dimensional spaces.

\emph{Pairings.}
Vectorize matrices using all their entries, so that the Euclidean inner product restricts to the trace inner product on symmetric matrices. For~$P_i=P_{E_i}$ and~$P_k=P_{E_k}$ impose~$L=P_iLP_k$. Extend each~$f_{ij}$ by zero outside~$B_j$. Then~\eqref{eq:first} is the matrix equation
\begin{equation*}
 f_{ij}^\top L=P_{B_j}L'\,,\qquad L'\in\FF_{jk}\,.
\end{equation*}
For~\eqref{eq:second} use~$Lf_{kh}=L''P_{B_h}$ with~$L''\in\FF_{ih}$. Membership in an earlier pairing space means that its projector fixes the vectorized form. With the earlier data fixed, these conditions and the literal equations form a homogeneous linear system in~$L$ and at most four independent lifts. Compute its joint kernel and then its image under the coordinate projection onto~$L$. By~\eqref{eq:projector} this gives precisely~$\FF_{ik}$.

\emph{Supports.}
The condition~$G[b_i]=0$ uses the row of coefficients given by~$b_i b_i^\top$. Take the complement of~$D_i$ relative to~$\Sym(E_i)$ by subtracting projectors. In Lemma~\ref{lem:cert} impose symmetry and~$Z=P_U ZP_U$ for support in~$U$. Orthogonality to a matrix space means its projector annihilates the vectorized matrix. Express positive semidefiniteness by~$Z=YY^\top$ and certify the range by~\eqref{eq:projector}. Both inclusions in the support equality are thus expressed by existential conditions.

\emph{Size.}
Let~$n$ count the nodes after preprocessing. Each input subtree is copied at most twice in~\eqref{eq:diff}, and pushing complements down does not duplicate nodes. Thus~$n$ is at most linear in the input length. Reserve at most two local coordinates per node. Use the coordinates of the subtree of~$i$ for~$E_i$. The two children have disjoint coordinate sets, so~\eqref{eq:parent} fits in at most~$2n$ coordinates, including all subsequent projections. For each node perform~$2n+1$ rounds of the first support computation, projecting onto the full current space once it has stabilized. Such a projection changes none of the data. Likewise pad each chain in Lemma~\ref{lem:cert} to~$2n$ steps with zero matrices after stabilization.

There are~$O(n^3)$ linear systems for pairings and~$O(n^2)$ support computations. Each joint lifting system has at most~$5(2n)^2$ scalar unknowns and~$O(n^2)$ scalar equations. Its coefficient matrix is formed entry by entry from the current coordinate maps and previously computed projectors before taking the kernel. The projector on this kernel has order~$O(n^2)$. Store intermediate scalar sums and products as new variables with defining equations, so that even products of several matrices use only equations of degree at most two. This yields a polynomial-time construction with small integer coefficients.

Every run of the recursion in the prescribed coordinates supplies a solution. The auxiliary reduction chains may differ, but every solution gives the same spaces and output vectors in the tree recursion with the chosen coordinates. Set~$z=b_r^\top b_r$. Appending~$z=0$ tests validity by~\eqref{eq:equiv}, while appending~$zt=1$ with a new variable~$t$ tests failure. Constant terms can be handled by fixed feasible or infeasible systems.
\end{proof}

This completes the proof of Theorem~\ref{thm:main}, using Canny's polynomial-space bound for the existential theory of the reals~\cite{Canny}. The polynomial bound concerns the size of the system of equations. It neither guarantees rational witnesses nor bounds their bit lengths.

\section{Projection identities and exact computations}\label{sec:checks}

\begingroup
\setlength{\abovedisplayskip}{4pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{4pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{1pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 2pt}
Two familiar laws illustrate different ways in which inner products force a lattice identity. One follows from equality of projection norms, the other from continuity of a difference of projections. We use the forms in~\cite[(3.6) and (4.7)]{MP}. Write~$P_A$ for orthogonal projection onto~$A$. The Sasaki implication is an orthogonal sum, so
\begin{equation*}
 A\to C=A^\perp\vee(A\wedge C)\,,\qquad x\in(A\to C)\ \Longleftrightarrow\ P_Ax\in C\,.
\end{equation*}

\paragraph{Godowski's equations.}
For~$n\ge3$, read subscripts modulo~$n$. We have
\begin{equation}\label{eq:godowski}
 \bigwedge_{i=1}^n(A_i\to A_{i+1})
 =\bigwedge_{i=1}^n(A_{i+1}\to A_i)\,.
\end{equation}
Indeed, for~$x$ on the left,~$P_{A_i}x$ lies in~$A_i\cap A_{i+1}$ and is the projection of~$x$ onto that intersection. By Pythagoras,
\begin{equation*}
 \|P_{A_{i+1}}x\|^2-\|P_{A_i}x\|^2
 =\|P_{A_{i+1}}x-P_{A_i}x\|^2\,.
\end{equation*}
Summing around the cycle makes the left side telescope to zero. Thus all projected vectors coincide and~$x$ lies on the right. Reversing the cycle gives equality.

\paragraph{The three-variable orthoarguesian law.}
Put
\begin{equation*}
 J=\bigl((A\to C)\wedge(B\to C)\bigr)\vee
    \bigl((A^\perp\to C)\wedge(B^\perp\to C)\bigr)\,.
\end{equation*}
The operator~$P_A-P_B$ maps the first subspace in this join into~$C$. It maps the second there as well, since~$P_A-P_B=P_{B^\perp}-P_{A^\perp}$. Boundedness and closedness of~$C$ extend the inclusion to~$J$. If~$x\in J$ and~$P_Ax\in C$, then~$P_Bx\in C$. This proves
\begin{equation}\label{eq:oa}
 (A\to C)\wedge J\le (B\to C)\,.
\end{equation}

\endgroup
\newpage
\paragraph{Computational examples.}
The script~\texttt{anc/check\_hilbert.py} gives the following results using exact rational arithmetic in SymPy. The node counts are for the tree~\eqref{eq:diff} after pushing complements to the leaves. The third column counts proper projections in~\eqref{eq:support}, excluding the initial identifications in~\eqref{eq:parent}.
\begin{center}
\begin{tabular}{@{}lrrl@{}}
\toprule
Equation & Nodes & Projections & Verdict\\
\midrule
Double orthocomplement & 7 & 1 & Valid\\
Orthomodular law & 23 & 2 & Valid\\
Distributive law & 27 & 0 & Invalid\\
Modular law & 31 & 0 & Invalid\\
Godowski's equation~\eqref{eq:godowski} for~$n=3$ & 71 & 3 & Valid\\
Orthoarguesian law~\eqref{eq:oa} & 131 & 4 & Valid\\
\bottomrule
\end{tabular}
\end{center}
The modular input is
\begin{equation*}
 X\vee(Y\wedge(X\vee Z))=(X\vee Y)\wedge(X\vee Z)\,.
\end{equation*}
It follows from~\eqref{eq:mod} with~$C=X\vee Z$. Conversely, replacing~$X$ by~$X\wedge C$ and~$Z$ by~$C$ recovers~\eqref{eq:mod}. The input for~\eqref{eq:oa} expresses~$U\le V$ as~$U=U\wedge V$.

Run~\texttt{python3 anc/check\_hilbert.py} to reproduce the table, or add~\texttt{-{}-trace} for the dimensions and output vector at each node. The script stores the Frobenius orthogonal complements of the pairing spaces. For instance,~\eqref{eq:first} requires~$L$ to be orthogonal to every~$f_{ij}M$ with~$M\in\FF_{jk}^\perp$ and~$\ran M\subseteq B_j$. Indeed, these~$M$ are exactly the annihilators of the restricted space, extended by zero, and~$\inner{L}{f_{ij}M}=\inner{f_{ij}^\top L}{M}$ in the Frobenius inner product.

The script uses rational bases, which need not be orthonormal. If the columns of~$U$ form a basis of the current subspace, a symmetric form supported there has the shape~$UGU^\top$. A trace constraint~$A$ becomes~$U^\top A U$ in these coordinates. A positive semidefinite separator~$Q$ for the compressed problem forces~$\ran G\subseteq\ker Q$ for feasible~$G\succeq0$, so the next subspace is~$U\ker Q$. At the final support~$\ran U$, the matrix~$U^\top$ gives quotient coordinates because its kernel is~$(\ran U)^\perp$.

At each support computation the script searches for a positive definite form on the current subspace or a nonzero matrix giving the next reduction in Lemma~\ref{lem:cert}. It verifies the signs by exact Schur complements and reports \texttt{UNKNOWN} if the bounded search is inconclusive. The proof of Theorem~\ref{thm:main} uses the full real algebraic algorithm and is independent of these computations.

The distinction matters even for a rational pencil. Consider
\begin{equation*}
 G(t,x)=
 \begin{pmatrix}t&x\\x&2t\end{pmatrix}
 \oplus
 \begin{pmatrix}x&2t\\2t&2x\end{pmatrix}\,.
\end{equation*}
The diagonal entries require~$t,x\ge0$, and the determinants give~$x^2\le2t^2$ and~$x^2\ge2t^2$. Thus~$G(t,x)\succeq0$ exactly for~$x=\sqrt{2}\,t$ and~$t\ge0$. For~$t>0$ the range is
\begin{equation*}
 \RR(1,\sqrt{2})\oplus\RR(1,\sqrt{2})\,.
\end{equation*}
The support therefore contains no nonzero rational vector. The example illustrates the limitation of rational search for general matrix spaces, independently of whether this pencil occurs in the tree recursion.

\end{document}